\documentclass[11pt,letterpaper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,microtype,xcolor}
\usepackage[hmargin=1.08in,top=0.94in,bottom=1.03in]{geometry}
\definecolor{ink}{HTML}{164E62}
\usepackage{hyperref}
\hypersetup{colorlinks=true,linkcolor=ink,citecolor=ink,urlcolor=ink,
pdftitle={Power-law spin-glass order on positive-density sets without moment assumptions},
pdfauthor={Yan Ru Pei},pdfkeywords={Spin glasses, long-range interactions, site dilution, heavy tails, overlap}}
\newcommand{\E}{\mathbb E}
\newcommand{\PP}{\mathbb P}
\newcommand{\ang}[1]{\langle #1\rangle}
\newcommand{\R}{\mathbb R}
\DeclareMathOperator{\sgn}{sgn}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\title{\bfseries Power-law spin-glass order on positive-density sets\\ without moment assumptions}
\author{Yan Ru Pei\\[2pt]\small\href{mailto:yanrpei@gmail.com}{\texttt{yanrpei@gmail.com}}}
\date{December 2026\\[2pt]\small\href{https://doi.org/10.5281/zenodo.25842268}{\nolinkurl{https://doi.org/10.5281/zenodo.25842268}}}
\begin{document}
\maketitle
\begin{abstract}
Keep any fixed positive fraction of the sites in a free or periodic cube in dimension \(d\). Put independent Ising bonds \(r^{-\alpha/2}X\) between retained sites at distance \(r\), with \(d<\alpha<2d\). For any fixed nonconstant real law of the multipliers, the disorder average of the squared site overlap tends to one jointly as the side length and inverse temperature tend to infinity. The bound is uniform over the retained sets and arbitrary independent spin priors. It gives order at sufficiently low fixed temperature. We adapt Chan's one-dimensional argument to metric spaces with upper bounds on ball sizes and covering numbers. Averaging the loss over a whole scale permits arbitrarily sparse regions.
\end{abstract}

\section{The result}

A subset occupying a fraction \(\rho>0\) of a lattice cube can have macroscopic holes or consist of many thin, disconnected pieces. If every retained pair interacts with a power-law strength, how much does the arrangement matter for low-temperature order? We give a bound uniform over such sets. It requires no lower bound on the number of occupied sites in any small box.

\paragraph{Geometry.}
Let \(\Lambda\) be a finite metric space of \(n\ge1\) points. Fix a real \(d>0\) and \(H\ge1\). Assume \(\operatorname{diam}(\Lambda)\le H n^{1/d}\) and, for every \(1\le u\le n^{1/d}\),
\begin{equation}\label{geometry}
 \max_{i\in\Lambda}|B(i,u)|\le H u^d,\qquad
 \mathcal N(\Lambda,u)\le H n/u^d .
\end{equation}
Here \(B(i,u)\) is a closed ball and \(\mathcal N\) is the minimum number of such balls of radius \(u\), centered in \(\Lambda\), covering \(\Lambda\). The ball bound extends to all \(u\ge1\) since \(|\Lambda|=n\).

\paragraph{Disorder.}
Let \(d<\alpha<2d\) and \(\beta>0\). For each unordered pair \(e=\{i,j\}\) of distinct sites at distance \(r_e\), take a deterministic coefficient \(a_e\) with
\[
        c r_e^{-\alpha/2}\le a_e\le C r_e^{-\alpha/2},
        \qquad 0<c\le C<\infty .
\]
Let the real multipliers \(X_e\) be independent. For constants \(0<p\le1\) and \(M,s>0\), assume that
\begin{equation}\label{mix}
 \mathcal L(X_e)=p\mu_e+(1-p)\nu_e,\qquad
 \mu_e([-M,M])=1,\qquad \operatorname{Var}(\mu_e)\ge s^2 .
\end{equation}
Here \(\mu_e,\nu_e\) are probability laws. There is no restriction on \(\nu_e\).

Given a nonnegative, nonzero weight \(W\) on \(\{-1,1\}^{\Lambda}\), possibly random and independent of the bonds, use the probability proportional to
\[
       W(\sigma)\exp\!\left(\beta\sum_{e=\{i,j\}} a_e X_e\sigma_i\sigma_j\right).
\]
For two conditionally independent draws \(\sigma,\tau\) with the same disorder and weight, put
\[
      q_I=|I|^{-1}\sum_{i\in I}\sigma_i\tau_i
         \quad(\varnothing\ne I\subseteq\Lambda),\qquad q=q_\Lambda .
\]
Write \(\ang{\cdot}\) for this sampling average and \(\E\) for expectation over all external randomness.

\begin{theorem}\label{main}
There are constants \(K<\infty\) and \(\beta_0>1\), depending only on \(d,H,\alpha,c,C,p,M,s\), such that for every such space and \(\beta\ge\beta_0\),
\begin{equation}\label{goal}
        1-\E\ang{q^2}\le K\bigl(n^{-1/2}+(\log\beta)^{-1/4}\bigr).
\end{equation}
\end{theorem}

\paragraph{Site dilution.}
Take any \(n\ge\rho L^d\) sites of \(\{1,\ldots,L\}^d\) in integer dimension \(d\) with Euclidean distance or shortest Euclidean distance modulo \(L\). The geometry assumptions hold with \(H\) depending only on \(d,\rho\). A ball contains at most \((2u+1)^d\) sites in either metric. Partition the cube into boxes of side \(\max(1,\lfloor u/\sqrt d\rfloor)\), shortening the last intervals where needed. One retained point in each occupied box covers that box's retained sites at radius \(u\). There are at most \(K_d L^d/u^d\) boxes since \(u\le L\), and the diameter is at most \(\sqrt d\,L\).

Every fixed nonconstant i.i.d.\ law satisfies \eqref{mix}. Choose two separated bounded intervals with positive mass and condition on a bounded interval containing both. Examples include fair signs and the Cauchy law. Centering and symmetry play no role. In particular, \(\alpha\) describes the deterministic scale of the bonds even when their variance does not exist.

For \(W=1\), \(\E\ang{q^2}=n^{-2}\sum_{i,j}\E\ang{\sigma_i\sigma_j}^2\). Thus at every sufficiently large fixed \(\beta\) the zero-field model has a strictly positive lower limit of this quantity as \(n\to\infty\). The theorem concerns finite-volume Gibbs probabilities. It neither constructs an infinite-volume specification for heavy tails nor determines the distribution of \(|q|\) at fixed temperature.

\paragraph{Relation to earlier work.}
Chan \cite[Theorems 3 and 4, \S8]{chan} proved the corresponding estimate for centered i.i.d.\ multipliers of finite positive variance on segments and cycles, including fair signs and arbitrary independent priors. Okuyama and Ohzeki \cite[Theorem 1]{oo} proved low-temperature order in arbitrary dimension for Gaussian power-law interactions. See also Franz \cite{franz} for one-dimensional Gaussian models.

The earlier manuscript \cite[\S\S8.1--8.3]{early} already contains the random selection of bounded bonds, the uniform comparison over all signs, the rank estimate and the scale choice used here. Its finite-volume proof on chains essentially permits dropping the moment assumption. The later version \cite[\S8.1]{chan} instead releases a Gaussian component on every crossing edge. We include the selected-bond proof with uniform constants for \eqref{mix}.

The box argument of Okuyama and Ohzeki \cite[\S III]{oo} uses zero padding and a volume ratio, which also accommodate a fixed positive density of occupied sites in the Gaussian case. Here we combine the disorder and geometry extensions. In place of padded boxes we build partitions from metric covers. A block can contain far fewer points than its diameter suggests. We count light children and close pairs over the entire scale before summing the losses.

\section{Comparison on a random set of bonds}

Write \(u_-=\max(0,-u)\). We use the finite-prior case of Chan's linear positivity theorem \cite[Theorem 3, (11)--(12)]{chan}. For a probability on finitely many vectors in the Euclidean unit ball, tilt the weights by \(\exp(vG\cdot z)\), with \(G\) standard Gaussian and \(v>0\). Two independent draws \(z,z'\) at the same \(G\) satisfy
\begin{equation}\label{lin}
 \E_G\ang{(z\cdot z')_-}\le D(v),\qquad
 D(v)=
 \begin{cases}
 1 & \log v<32,\\
 \min\{1,(8\log\log v+17)/\log v\} & \log v\ge32 .
 \end{cases}
\end{equation}
The bound is uniform in the prior and dimension. Below, \(K\) may change between occurrences and has the parameter dependence of Theorem~\ref{main}.

\begin{lemma}\label{cross}
Let \(A,B\) be disjoint sets of sizes \(m,h\ge1\). Suppose all distances between them lie in \([r,R]\), \(r>0\). With \(v=cs\beta R^{-\alpha/2}\sqrt{mh}\),
\begin{equation}\label{cmp}
 \E\ang{(q_Aq_B)_-}
 \le \frac{D(v)+K\sqrt{1/m+1/h}}{p}
       +Kmh(\beta r^{-\alpha/2})^3 .
\end{equation}
\end{lemma}

\begin{proof}
Following \cite[\S8.1, (23)]{early}, generate the crossing multipliers by independent Bernoulli indicators \(I_{ij}\) of parameter \(p\), using \(\mu_e\) on a success and \(\nu_e\) otherwise. Condition on \(W\), the noncrossing bonds, the indicators and all failed draws. Replace each successful multiplier by an independent Gaussian of the same conditional mean and variance.

For a fixed test of two replicas bounded by one in absolute value, the conditional expectation changes by at most \(Kmh(\beta r^{-\alpha/2})^3\). Indeed, differentiate the Gibbs average of a function of \(k\) replicas with respect to the coefficient of \(\sigma_i\sigma_j\) in the exponent. This inserts the factor
\[
       \sum_{a=1}^k\sigma_i^a\sigma_j^a-k\sigma_i^{k+1}\sigma_j^{k+1}
\]
under the average with one more replica. Three derivatives starting at \(k=2\) are bounded by \(4\cdot6\cdot8\). Replace one bond at a time and expand at coefficient zero through degree two. The first two moments match and the third absolute moments of both multipliers are bounded in terms of \(M\). No failed draw enters this Taylor estimate.

In the Gaussian system split off, on each success, an independent centered Gaussian of standard deviation \(cs\beta R^{-\alpha/2}\) in the exponent coefficient. This is possible by the two lower bounds on \(a_e\) and \(\operatorname{Var}(\mu_e)\). Conditional on the remaining randomness, the new field acts on the vectors
\[
       z(\sigma)=(I_{ij}\sigma_i\sigma_j)_{(i,j)\in A\times B}/\sqrt{mh}.
\]
Their norms are at most one. The induced prior can depend on the indicators but is independent of the split-off field. Thus \eqref{lin} applies at strength \(v\).

For every pair of configurations,
\[
 |z(\sigma)\cdot z(\tau)-p q_Aq_B|\le\Delta,\qquad
 \Delta=\frac1{mh}\max_{\varepsilon_i,\eta_j\in\{-1,1\}}
       \left|\sum_{i\in A,j\in B}(I_{ij}-p)\varepsilon_i\eta_j\right|.
\]
For fixed signs the sum has exponential moment at parameter \(u\) at most \(\exp(mhu^2/2)\), by independence and the centered bounded-variable estimate. Summing over both signs of the sum and all \(2^{m+h}\) choices, then applying Jensen's inequality, gives
\[
      \E\Delta\le\inf_{u>0}
      \frac{(m+h+1)\log2+mhu^2/2}{umh}
      \le K\sqrt{1/m+1/h}.
\]
Since \(p(q_Aq_B)_-\le (z(\sigma)\cdot z(\tau))_-+\Delta\), averaging gives the first term of \eqref{cmp} in the Gaussian system. Apply the replacement estimate to the original test \((q_Aq_B)_-\) to finish.
\end{proof}

\section{Agreement on terminal blocks}

Set \(\gamma=\alpha/(2d)\), so \(1/2<\gamma<1\). Let a nonempty block \(I\) have \(m\) points and diameter at most \(J N^{1/d}\), where \(N\ge1\) and \(J=2H+4\). Here \(N\) measures scale and can be much larger than \(m\). Every internal coefficient \(\theta_e=\beta a_e\) satisfies \(\theta_e\ge cJ^{-\alpha/2}\beta N^{-\gamma}\).

\begin{lemma}\label{terminal}
For every such block,
\begin{equation}\label{small}
    1-\E\ang{|q_I|}\le 1-\E\ang{q_I^2}
       \le K\bigl(m^{-1/2}(1+\beta^{-1}N^\gamma)\bigr).
\end{equation}
\end{lemma}

\begin{proof}
We use Chan's rank version of the single-edge estimate \cite[\S8.2]{early}. For one edge, let \(X,X'\) be independent with its multiplier law. Uniformly in \(x\in\R\),
\[
      \PP(|x-X'|\ge s/2)\ge p s^2/(16M^2).
\]
Indeed, under \(\mu_e\) and for \(|x|\le2M\), the squared distance has mean at least \(s^2\) and is at most \(9M^2\). Splitting at distance \(s/2\) gives the bound. For \(|x|>2M\) the event is certain under \(\mu_e\), since \(s\le M\).

Freeze all other inputs and write \(g(x)=\ang{\sigma_i\sigma_j}\) at \(X=x\). Separating the two signs of this spin product gives \(g(x)=\tanh(b+\theta_e x)\) for some \(b\), or a constant \(1\) or \(-1\). By the addition formula,
\[
     |g(x)-g(y)|\ge \tfrac12(1-g(x)^2)\tanh(\theta_e |x-y|).
\]
Define \(z_e(x)=\E_{X'}\sgn(x-X')\) with \(\sgn(0)=0\). This score is centered at \(X\) and bounded by one. Exchangeability and monotonicity give
\begin{align*}
       \E_X[z_e(X)g(X)]&=\tfrac12\E_{X,X'}|g(X)-g(X')|\\
       &\ge c_1\min(1,\theta_e)\,\E_X[1-g(X)^2],
\end{align*}
where \(c_1>0\) follows from the distance bound and concavity of \(\tanh\) on the positive half-line.

Average and sum over unordered edges in \(I\). The left side is at most
\[
       \E\max_{\sigma\in\{-1,1\}^I}
       \sum_{\{i,j\}\subset I} z_{\{i,j\}}(X_{\{i,j\}})\sigma_i\sigma_j
       \le K m^{3/2}.
\]
For the last inequality use the exponential moment estimate from Lemma~\ref{cross} with \(2^m\) choices and parameter \(m^{-1/2}\). The sum of \(1-\ang{\sigma_i\sigma_j}^2\) over these edges equals \(m^2(1-\ang{q_I^2})/2\), since diagonal pairs contribute zero. The lower bound on \(\theta_e\) now proves \eqref{small}.
\end{proof}

\section{Averaging over a whole scale}

\begin{proof}[Proof of Theorem~\ref{main}]
We use the scales of \cite[\S8.3]{early}, now determined by covering radii. Put \(\delta=(1-\gamma)/32\) and \(y=\log\beta\).

\paragraph{A common sequence of scales.}
Start at \(N=n\). With \(t=\log N\), stop if \(y\ge2\gamma t/3\). Otherwise take the next scale to be
\[
            x=N^{\gamma+\delta}/\beta,\qquad
            t/6\le\log x\le(1-31\delta)t .
\]
Indeed \(\gamma/3>1/6\) and \(\gamma+\delta=1-31\delta\). Thus the descent is finite. At each split \(t>3y/(2\gamma)\), so for sufficiently large \(y\) the ratio \(x^{1/d}/N^{1/d}\) is at most \(1/2\).

At each scale \(N\) choose a cover by at most \(Hn/N\) balls of radius \(N^{1/d}\), using just one root with radius \(Hn^{1/d}\) at the first scale. Assign each site to a covering center at the last scale. Going upwards, assign each center to a covering center at the preceding scale. The sites descending from a common center form a block. Drop empty blocks. This gives nested partitions \(\mathcal P_N\) such that
\begin{equation}\label{blocks}
      |\mathcal P_N|\le Hn/N,\qquad
      \operatorname{diam}(I)\le JN^{1/d},\qquad |I|\le K N
      \quad(I\in\mathcal P_N).
\end{equation}
The diameter bound follows by summing the geometric series of radii along each chain and using the triangle inequality. The population bound follows by centering a ball at any point of \(I\).

\paragraph{The comparison at one split.}
Choose a parent \(I\in\mathcal P_N\) with probability \(|I|/n\), then choose two children \(A,B\) independently with probabilities \(w_A=|A|/|I|\). All these choices are independent of the spins and disorder. Write \(\mathbf E\) for expectation over the choices. We claim
\begin{equation}\label{whole}
           \mathbf E\,\E\ang{(q_Aq_B)_-}\le Kt^{-1/2}.
\end{equation}

Call a child light if it has fewer than \(xN^{-\delta/2}\) sites. The marginal probability of selecting any given child \(A\) is \(|A|/n\). By \eqref{blocks}, the probability of selecting a light child on either draw is at most
\[
                2(Hn/x)\, x N^{-\delta/2}/n=2H N^{-\delta/2}.
\]
Next put \(r=N^{(1-\delta)/d}\). If any two points, one in each child, have distance less than \(r\), then all such pairs have distance at most \((1+2J)r\), because \(x^{1/d}\le r\). This includes repeated children. In each \(I\) the number of ordered site pairs this close is at most \(K |I|r^d\). Therefore the probability of choosing such children is at most
\[
       \sum_{I\in\mathcal P_N}\frac{|I|}{n}\,
             \frac{K |I|r^d}{|I|^2}
       \le K r^d/N=K N^{-\delta}.
\]
On both exceptional events bound the test by one.

For all other pairs use Lemma~\ref{cross} with \(R=J N^{1/d}\). Both populations lie between \(xN^{-\delta/2}\) and \(Kx\). Thus \(v\ge c_2 N^{\delta/2}\) for some \(c_2>0\), giving \(D(v)\le K t^{-1/2}\) by \eqref{lin}. The selection error is at most \(K N^{-1/12+\delta/4}\). The replacement error is bounded by
\[
      K x^2\beta^3 N^{-3\gamma(1-\delta)}
        =K\beta N^{-\gamma+2\delta+3\gamma\delta}
        \le K N^{-\delta},
\]
using \(\beta<N^{2\gamma/3}\) and \(6\delta\le\gamma/3\). This proves \eqref{whole}.

\paragraph{Loss and stopping.}
For each parent let \(\ell_I=\sum_A w_A|q_A|-|q_I|\ge0\). Taking a difference of squares as in \cite[(16)]{chan} gives
\[
     \ell_I^2\le \left(\sum_Aw_A|q_A|\right)^2-q_I^2
              =2\sum_{A,B}w_Aw_B(q_Aq_B)_-.
\]
Hence \(\mathbf E\,\E\ang{\ell_I}\le K t^{-1/4}\) by \eqref{whole} and Jensen's inequality. This expected loss equals the increase from scale \(N\) to \(x\) in
\[
                 \sum_{I\in\mathcal P_N} (|I|/n)\,\E\ang{|q_I|}.
\]
Read backwards, the logarithms of splitting scales start above \(3y/(2\gamma)\) and increase by a factor at least \((1-31\delta)^{-1}\) at each step. Thus the sum of the losses is at most \(K y^{-1/4}\).

At the terminal scale \(N\), Lemma~\ref{terminal} bounds the weighted mean deficit by
\[
   K(1+\beta^{-1}N^\gamma)\frac1n\sum_{I\in\mathcal P_N}\sqrt{|I|}
     \le K(1+\beta^{-1}N^\gamma)N^{-1/2}
\]
by Cauchy--Schwarz and \eqref{blocks}. If there has been a split then \(\log N\ge y/6\). At stopping, \(\beta^{-1}N^{\gamma-1/2}\le N^{\gamma/3-1/2}\le N^{-1/6}\), so this deficit is at most \(K e^{-y/36}\). The same holds for a terminal root with \(\log n\ge y/6\). For a smaller root \(n^\gamma\le\beta\) gives the bound \(K n^{-1/2}\). Telescope from the root and use \(1-q^2\le2(1-|q|)\).
\end{proof}

\section*{Lean companion}
The \href{https://doi.org/10.5281/zenodo.25842230}{Lean source archive}
(\nolinkurl{10.5281/zenodo.25842230}, revision \texttt{0a031580bf2e})
contains conditional proofs in \texttt{MetricReduction.lean}.
Lines 61--74 prove \eqref{goal}, lines 77--92 give the two limiting statements and lines 96--111 treat site dilution.
The archive verifies the covering argument, the one-bond inequalities and the accumulation of errors over bonds and scales.
Two inputs remain explicit in \texttt{metric\_reduction}.
The first is Chan's estimate \eqref{lin}.
The second, \texttt{Slices}, asks for representations of certain scalar expectations by one-edge laws and by a sequence of replacements.
The code matches these expectations without requiring a common realization of all auxiliary variables.
Constructing the representations for the bonds in \eqref{mix}, including the Gaussian split and the uniform moment bounds on successful draws, remains outside the formal proof.

\section*{AI assistance}
AI tools contributed to proof development, literature searches, drafting and independent checks of the argument.

\end{document}